\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,calc}
\usepackage{graphicx,xcolor,enumitem}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage{bookmark,fancyhdr}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\setlist{itemsep=3pt,topsep=5pt}
\hypersetup{pdfauthor={Chunqing Liu; Chuyu Liu},pdfsubject={Critical nonvanishing and rational projection obstructions in synthetic arithmetic cohomology}}

\title{Critical Nonvanishing and Rational Projection Obstructions in Synthetic Arithmetic Cohomology}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that zero-width critical first cohomology need not vanish on
the original reference lattice of synthetic arithmetic cohomology. The
union of two specified one-axis, three-letter signed Tate families
contains infinitely many nonzero objects at rational cutoffs \(t=1/n\),
and the maximum of their entropy lengths, multiplied by \(\sqrt n\), has
positive limsup. We identify the finite uniquely divisible cokernel in
the original integral \v{C}ech complex and prove uniform real inverse
estimates for a moving small cutoff. The key step verifies the
prefix-zero and current-slice identity of each lift in one common
high-vertex flag. A determinant comparison on two fixed actual bands
relates the critical lengths to exact prime-power lengths; a
nonvanishing Mellin residue forces quantitative nonvanishing. We further
identify the denominator quotient of every nonzero integer multiple of
the conjugated physical subband projector on its source lattice.
Rational preservation is equivalent to vanishing of the critical
obstruction. The argument is relative to the fixed original SAC framework and its
inherited Artin holomorphy, critical-line and positive-interpolation
inputs. The new analytic argument introduces no additional Riemann
hypothesis or preservation assumption. The counterexamples are specified by infinite existence in
explicit families; no individual numerical index is evaluated.

\end{abstract}


\noindent{\small This work is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\medskip
\section{Introduction}\label{introduction}

We work in the actual integral and rational categories of Synthetic
Arithmetic Cohomology I--III at the fixed commit \[
\texttt{5fb5af031f96140e0879663415a68e2969072960}.
\] All scalar widths and Tate cutoffs below are in physical units. The
original question in SAC III, §42.3, printed pp.~289--290, asks whether
a scalar Tate word of adjusted width zero can have nonzero first
cohomology on a lattice input. Rank and all local realizations leave
this possibility open. We prove that it occurs on the original reference
lattice, already for words with three signed Tate letters. All results
are relative to the original SAC framework and its inherited foundational
inputs, specified in Section~5.

Let \(b=10^{100}/2-100\) be the reference width and let \(\mathsf W\) be
the original reference lattice with its rational live support action.
Fix one live axis. For \(j=2,3\) and \(0<t<1\), put \[
 V_{t,j}=\mathcal O((1-t)\infty)
           X_tX_jX_{j+1}^{-1},\qquad
 T_j(t)=H^1_{\rm arith}(V_{t,j};\mathsf W),\qquad
 \lambda_j(t)=\ell(T_j(t)).                         \tag{1.1}
\] The physical scalar width is \(1-t\), and \[
                (1-t)+t+j-(j+1)=0.                 \tag{1.2}
\] There are precisely three letters, with signs \(+,+,-\). No extra
coefficient system, change of the reference lattice, anchor restriction,
or additional axis enters (1.1). Auxiliary axes occur only in the proof
of the estimates.

\textbf{Theorem 1.1 (critical nonvanishing).} There are infinitely many
positive integers \(n\) for which \[
                 T_2(1/n)\ne0\quad\hbox{or}\quad T_3(1/n)\ne0.
                                                               \tag{1.3}
\] These are actual finite uniquely divisible objects of rank zero, and
all their local realizations vanish. Moreover \[
 \limsup_{n\to\infty}\sqrt n\,
       \max\{\lambda_2(1/n),\lambda_3(1/n)\}>0.       \tag{1.4}
\] Thus the universal implication proposed in the original equality case
is false.

We prove an explicit bound at every nontrivial zeta zero. Write \[
 A(s)=2\cdot3^s-2^s-4^s,
 \qquad \Delta_n=\lambda_2(1/n)-\lambda_3(1/n).
\] If \(\rho=\beta+i\gamma\), \(0<\beta<1\), is a zero of \(\zeta\) of
multiplicity \(m_\rho\), then \[
 \limsup_{n\to\infty}n^{1-\beta}|\Delta_n|
 \ \ge\
 \frac{m_\rho\,|(2^{1-\rho}-1)A(\rho)|}
 {b\,|\rho(1-\rho)|\,(1+2^{1-\beta})}>0.             \tag{1.5}
\] Given the cited SAC results, the Mellin argument requires neither an
additional Riemann hypothesis nor a numerical value of a zero. The
existence of a nontrivial zero and functional-equation symmetry give a
zero with real part at least \(1/2\), which already implies (1.4).

The construction specifies two word types and the entire rational
sequence of parameters. It does not identify a preassigned integer \(n\)
or decide which word is nonzero at that integer. Statement (1.3) is an
existence theorem for infinitely many members of these explicit
families; it is stronger than a generic example of an invisible
cokernel, but is not an individually evaluated numerical example.

\subsection{The mechanism}\label{the-mechanism}

The proof compares readings on the two fixed physical intervals
\([2,3)\) and \([3,4)\). Original cutoff division gives an exact
prime-power formula for the full finite torsion cokernel of the cutoff
change on each band. The critical restriction map has a different,
uniquely divisible cokernel. Uniform real inverses identify both
readings with the same old wide wires. The resulting real maps differ in
rank by \(O(t)\), and their maps and inverses have real costs polynomial
in \(\log(1/t)\). Haar volume then controls their determinant difference
by \(O(t\,\operatorname{polylog}(1/t))\). The only missing terms in this
comparison are the actual critical entropy lengths in (1.1).

If those lengths vanished, the associated prime-power difference would
satisfy an estimate incompatible with the Mellin poles at the nontrivial
zeros of \(\zeta\). Keeping the lengths gives the quantitative bound
(1.5). The arithmetic input is the exact interval denominator formula of
SAC III, Theorem 27.3 and its integral refinement. The analytic input is
the elementary Mellin transform of the Chebyshev function and the
existence of a nontrivial zero.

\subsection{Relation to physical
projections}\label{relation-to-physical-projections}

For each word in (1.1) take the actual leg \(I_*=[5,6)\), put
\(U=V_{t,j}(I_*)\), and write \[
 0\longrightarrow L=\Gamma(U)\xrightarrow f
 Y=\Gamma(U|_{I_*})\longrightarrow T_j(t)\longrightarrow0.
                                                               \tag{1.6}
\] Let \(e\) be the actual integral projection of \(Y\) onto the subband
\([5,11/2)\). The real idempotent \[
                   P=f_\infty^{-1}e_\infty f_\infty             \tag{1.7}
\] is a rational lattice arrow if and only if \(T_j(t)=0\). For every
nonzero integer \(m\), its actual denominator quotient is canonically
isomorphic to \(T_j(t)\), and \[
                              D(mP)=\lambda_j(t).               \tag{1.8}
\] Theorem 1.1 therefore provides infinitely many actual failures of
rational lattice preservation for the fixed proper subband (1.7). We
prove the more general partition statement below.

\section{The original integral complex and finite
coefficients}\label{the-original-integral-complex-and-finite-coefficients}

We retain the categories \(\mathsf A,\mathsf Q\), their exact
localization \(\pi:\mathsf A\to\mathsf Q\), and the reference lattice of
{[}SAC II, Theorem 9.15{]}. In {[}SAC III, §6.3{]} its physical width is
fixed as \[
                         b=10^{100}/2-100.
\] An integral lattice is an object of \(\mathsf A\); its discrete
component embeds in its real Banach realization. A finite object has
finite entropy length and zero Banach target. The word ``finite'' does
not mean a finite ordinary set. Rank-zero rational objects are
represented by finite uniquely divisible objects. Entropy is faithful on
these objects {[}SAC II, Proposition 3.11 and §7.1{]}. It is not the
same invariant as arithmetic rank.

Fix one live axis \(x\), its original test block \(B_x\), and its
integral live support \(S\). Put \(R=A'_S\). An idempotent
\(e\in M_d(R)\) evaluates to the integral lattice \(e\mathsf W^d\). The
integral model and scalar matching of {[}SAC III, Definition 7.12 and
Theorem 26.5; SAC II, Theorem 39.2{]} are used throughout. Auxiliary
groups introduced later remain inside \(S\). They do not change the
input or add live axes to the word in (1.1).

\subsection{A finite model of the full
complex}\label{a-finite-model-of-the-full-complex}

For a one-axis signed word \(F=Z(D)\), write \(W_F(E)=W_Z(D+E)\) at old
wide vertices. Choose \(P=a\infty_x\) and a uniform pin \(K\) at a
finite prime, with sufficiently large durations that \(D+P,D+K,D+P+K\)
are old wide for the actual word presentations. For (1.1) the choices
can be fixed independently of sufficiently small \(t\). Set \[
 L=W_F(P),\qquad N=W_F(K),\qquad H=W_F(P+K).
\] The finite \v{C}ech calculation is \([L\oplus N\xrightarrow{(i,-k)}H]\),
where \(i,k\) are the original increases. The map \(k\) is split monic
over \(R\). If \(M=\operatorname{coker}k\) and \(q:H\to M\), a
triangular change of coordinates splits off the contractible complex
\([N\xrightarrow{-1}N]\). What remains is \[
                    [L\xrightarrow{f}M],\qquad f=qi,              \tag{2.1}
\] in degrees zero and one. The quotient \(M\) is a finite projective.
Disjointness of \(K\) and infinity identifies it with the original
\(P\)-slot of \(F(P)\), and identifies \(f\) with actual restriction.

This is a model of the full, untruncated cohomology. The finite \v{C}ech
recovery theorem and its slot version compare it with the chart complex
by quasi-isomorphisms {[}SAC I, Definition 11.8, Lemma 11.9 and
Propositions 11.13--11.18; SAC III, §21.1{]}. All eliminated terms split
before realization. Where exact filtered colimits are needed for the
construction, one uses the exact Ind-enlargement specified in {[}SAC
III, §24.1{]}, then returns to this finite complex. No limiting window
is substituted for the original object.

\subsection{Reduction of the actual
differential}\label{reduction-of-the-actual-differential}

For each prime \(p\), positive integer \(k_0\), and \(m=p^{k_0}\), the
idempotent splitting gives the natural identity \[
                   (e\mathsf W^d)/m=e_m(\mathsf W/m)^d.           \tag{2.2}
\] It holds for compressed matrices and for the split quotient \(M\).
Thus the reduction of (2.1) is the same elimination of the original
reduced \v{C}ech diagram. The scalar matching extends that diagram to
\(R_m^+(B_x)\), acting on the same \(\mathsf W/m\). Split eliminations
remain valid under this extension. We have not interchanged arbitrary
cohomology with reduction.

For a scalar signed Tate word, the sensor width interval is the
singleton \[
                         h=d+\sum_i\sigma_iq_i.
\] The two sensor inertia bounds include equality: for one axis,
\(h\le0\) excludes degree zero, while \(h\ge0\) excludes degree one.
These are the finite-coefficient bounds of {[}SAC I, Definition 11.5;
SAC III, Definition 11.6 and Theorems 11.7, 11.15{]}, not the strict
rational theorem. The scalar-filtration proof in III, pp.~75--76,
extends the bounds from \(\mathbf F_p\) factors to every finite exponent
and allows both Tate signs. Hence at \(h=0\) \[
                         f_m:L/m\xrightarrow{\sim}M/m             \tag{2.3}
\] for every \(p,k_0\).

\textbf{Lemma 2.1 (the actual critical cokernel).} Assume \(h(F)=0\). On
the reference lattice the integral kernel of (2.1) is zero. Its cokernel
\(C\) is finite and uniquely divisible; it represents the original
\(H^1_{\rm arith}(F;\mathsf W)\). All its local realizations vanish, and
\[
                        d_\infty(f)=\ell(C),\qquad
                        \ell(C)=0\ \Longleftrightarrow\ C=0.     \tag{2.4}
\]

\textbf{Proof.} Fix one prime. Injectivity in (2.3) for all its powers
gives \[
                (\ker f)_d\subseteq\bigcap_{k\ge1}p^kL_d=0
\] by {[}SAC II, Theorem 7.8{]}. Componentwise exactness and
faithfulness give \(\ker_{\mathsf A}f=0\). Right exactness gives
\(C_d/pC_d=0\). Its lattice quotient \(\Lambda(C)\) also has zero
reduction. The index formula of the same theorem gives \[
                  r(C)\log p=r(\Lambda(C))\log p
                            =\ell(\Lambda(C)_d/p)=0.
\] Thus \(C\) is finite {[}SAC II, pp.~33--34{]}. This proves finiteness
without assuming that a zero-rank object is zero.

Apply multiplication by \(m\) to \(0\to L\to M\to C\to0\). The two
lattice components are torsion-free. The multiplication snake is
therefore \[
 0\to C_d[m]\to L_d/m\xrightarrow{f_m}M_d/m\to C_d/m\to0.         \tag{2.5}
\] Both end terms vanish. Multiplication by every nonzero integer is an
isomorphism on \(C\). Exact localization identifies \(\pi C\) with the
original critical first cohomology, and the rank-zero equivalence
returns \(C\) itself. The local-realization theorem annihilates it at
every place. Finally {[}SAC II, Corollary 7.16{]} gives (2.4), because
the finite-primary defects vanish, and Proposition 3.11 gives faithful
entropy. The cone of the degree-zero map \(f\) places \(C\) in degree
zero; the \v{C}ech convention (2.1) places it in degree one. This accounts
for the positive sign in (2.4). \(\square\)

The entropy formula in {[}SAC III, §42.3{]} assumes rank-zero input when
entropy replaces rank. The input here is the rank-one lattice
\(\mathsf W\). That formula does not set \(\ell(C)\) to zero. The
invisible examples of {[}SAC II, Theorem 9.18{]} supply a negative
control for precisely this distinction.

\textbf{Lemma 2.2 (positive width integrally).} If a signed one-axis
scalar word \(U\) has positive adjusted width, then
\(H^1_{\mathsf A}(U;\mathsf W)=0\), and its integral sections form a
lattice.

\textbf{Proof.} The pin model presents
\(C_U=H^1_{\mathsf A}(U;\mathsf W)\) as a cokernel. The upper sensor
bound gives \(C_U/p^kC_U=0\) by right exactness. Strict rational inertia
{[}SAC III, Lemma 42.2{]} gives \(\pi C_U=0\), so \(C_U\) is finite
locally torsion. Each primary part is the inverse limit of its
prime-power quotients {[}SAC II, Lemma 7.2{]}; all those quotients
vanish. Hence \(C_U=0\). Sections are a kernel between lattices, and
therefore a lattice {[}SAC II, Theorem 5.4{]}. No integral projective
splitting of the non-wide sections is asserted. \(\square\)

\subsection{The same cokernel on a true
leg}\label{the-same-cokernel-on-a-true-leg}

Put \(U=X_t(D_t)\), \(J=[j,j+1)\), and \(F=U(-J)=V_{t,j}\). By the
definition of an effective leg, multiplication by \(J\) changes the word
by \(X_{j+1}X_j^{-1}\). The signed width is therefore exactly zero for
\(F\), and exactly one for \(U\).

Choose a fixed large \(P=a\infty\). At high twists the leg map
\(i:W_F(P)\to W_U(P)\) is split monic, with integral quotient \(Q\)
{[}SAC III, Theorem 27.3(1){]}. Part (2) of that theorem identifies
\(Q\) with the low \(J\)-slot and identifies the two \(P\)-slots
\(M_F\simeq M_U\). For sufficiently small \(t\), \(U\) is already old
wide because \(1-t\ge C_{\rm Tate}t\). Ordinary increase
\(a:W_U(0)\to W_U(P)\) is then split. Eliminating either summand from \[
              [W_F(P)\oplus W_U(0)\xrightarrow{(i,-a)}W_U(P)]
\] gives the two actual models: eliminating the second summand gives the
pin complex for \(F\), using \(M_U\simeq M_F\); eliminating the first
gives the leg differential \(-r:W_U(0)\to Q\), identified with \(r\) by
negating the last term. This identifies their kernel, cokernel, and
prime-power reductions without an appeal to coinciding ranks.

For any positive \(U=F(I)\) which is not old wide, Lemma 2.2 gives the
exact integral pin row \(0\to\Gamma(U)\to W_U(P)\to M_U\to0\). The same
two-quotient calculation in \(\mathsf A\) gives the actual sequence \[
       0\to\Gamma(F(I))\xrightarrow{r}
       \Gamma_I(F(I))\xrightarrow{\partial} C\to0.                \tag{2.6}
\] The middle term is an integral projective computed at high width; the
source is an evaluated lattice. This distinction will be retained in the
projection argument.

\section{Two fixed leg readings detect a critical
obstruction}\label{two-fixed-leg-readings-detect-a-critical-obstruction}

All source references use the fixed commit specified in Section 1. Use
the original reference width \(b\) and a single live axis.

\subsection{The two word families}\label{the-two-word-families}

Let \(D_t=(1-t)\infty\), \(J_2=[2,3)\), \(J_3=[3,4)\). For
\(j\in\{2,3\}\) and small \(t>0\), put \[
 V_{t,j}=X_t X_j X_{j+1}^{-1}(D_t),\qquad
 \lambda_j(t)=\ell(H^1_{\rm arith}(V_{t,j};\mathsf W)).
\] The physical width is \(1-t\), and the three letters have signs
\(+,+,-\). Thus the adjusted width is \(1-t+t+j-(j+1)=0\). The input is
the original reference lattice \(\mathsf W\), with the indicated
integral live support. The length is that of its actual finite uniquely
divisible obstruction.

\textbf{Theorem 3.1 (actual comparison and nonvanishing).}

Write \(\psi(x)=\sum_{p^m\le x,\ m\ge1}\log p\), and put
\(g(x)=2\psi(3x)-\psi(2x)-\psi(4x)\). There are constants \(C,k>0\) such
that for every sufficiently small \(u>0\), \[
 \left|
 \lambda_2(u)-\lambda_2(2u)-\lambda_3(u)+\lambda_3(2u)
 + \frac1b\int_u^{2u}g(1/q)\,dq
 \right|\le C u(1+|\log u|)^k .                                      \tag{3.1}
\] For \(\Delta_n=\lambda_2(1/n)-\lambda_3(1/n)\) and any nontrivial
zero \(\rho=\beta+i\gamma\) of \(\zeta\) of multiplicity \(m_\rho\), \[
 \limsup_{n\to\infty} n^{1-\beta}|\Delta_n|
 \ \ge\
 \frac{m_\rho |(2^{1-\rho}-1)(2\cdot3^\rho-2^\rho-4^\rho)|}
      {b|\rho(1-\rho)|(1+2^{1-\beta})}>0.                            \tag{3.2}
\] In particular at least one of the two specified families contains
actual nonzero critical first cohomology along an infinite subsequence
of the reciprocals of positive integers. These are counterexamples on
the original reference lattice. The argument does not identify a
particular numerical \(n\) or which fixed \(j\) works on an infinite
subsequence.

\subsection{Uniform real critical
inverse}\label{uniform-real-critical-inverse}

Use the family parameter \(N=1+|\log t|\), with all widths and
reciprocal cutoffs moderate. Denote by \(L_t=W_{X_t}(D_t)\) the old wide
wire. Take \(t\) small enough that all these wires are old wide. Choose
\(h>0\) a sufficiently large fixed constant. The ordinary marker
differential for \(V_{t,j}\) is \[
 F_{t,j}:W_{V_{t,j}}(h\infty)
       \longrightarrow\Gamma_{h\infty}(V_{t,j}(h\infty)).
\] Its real inverse is jointly tame at parameter \(N\).

We spell out the uniformity needed in the real approximation argument of
Appendix A. All words have length three, all cutoffs are bounded above
by four, and the twists vary in a bounded set. Choose \(h\) greater than
the old costs of the two three-letter words and large enough for all
mixed comparison top vertices of Appendix A. This single choice is
possible because the \(x\)-masses and total letter costs there are
bounded independently of the small cutoff, and at these top vertices
each \(x\)-allowance can be taken at most one by III 17986--18012. Use
\(r_k=h2^{-k}\), \(s_k=r_k/2\), and \(\epsilon_k=\kappa r_k\). Choose
\(\kappa>0\) so small that \(2\kappa h<1\) and
\(2\kappa(3+\sum C_i)<1/16\). In the \(k\)-th comparison lower only the
letters with \(q_i>2\epsilon_k\), keeping the other letters unchanged.
The absolute cutoff residual and all original letter costs of the lower
word together are at most \(2\kappa r_k(3+\sum C_i)<r_k/16\). Every
changed interval has endpoint ratio greater than two and its lower
endpoint equals \(\epsilon_k\). Thus the inward and outward smoothings
in Appendix A work at the same scale and the ratio on the short marker
remains \(s_k/\epsilon_k=1/(2\kappa)\). There is no use of a marker
inverse of duration \(h/t\) on the small letter.

At stage \(n\), the common subdivision into \(2^{n+c_0}\) pieces gives
error at most \(r_k/16\) for \(0\le k<n\) with one fixed \(c_0\). The
signed masses, time supports, derivatives, required seam allowances and
auxiliary pin increases in the proof of Appendix A are all moderate at
parameter \(N+n\). In particular the only possibly smaller unchanged
cutoff \(t\) has reciprocal at most \(e^N\). The proof uses general
rational families of III 14979--15048, hence puts no simultaneous
arithmetic denominator requirement on the auxiliary arrows. The
assembled real trials have both inverse errors of rank \(\ll e^{-cn}\),
with fixed \(c>0\) and implicit constant. Apply II 32982--33017(3) to
consecutive differences, using the pointwise real isomorphism to compare
ranks, and then part (ii) to sum in cost. This proves joint tameness of
the real inverses. The norm estimates are at parameter \(N\), not a
positive power of \(1/t\).

\subsection{From the ordinary marker to either fixed
leg}\label{from-the-ordinary-marker-to-either-fixed-leg}

Write \[
 Q_{t,J}(D)=\Gamma_J(X_t(D)),\qquad
 r_{t,J}:L_t\longrightarrow Q_{t,J}(D_t).
\] For each individual \(t\), the last object is an integral projective
by increasing at infinity to old wide vertices and using III
15017--15038. The leg is fixed, so the same construction is jointly tame
in the general rational family category. The individual integral
calculation and the real family calculation have the same realization by
the naturality of the quotient. No simultaneous integral splitting in
variable cutoff is required.

The kernel of \(r_{t,J_j}\) is zero and its cokernel is the actual
critical \(H^1\) defining \(\lambda_j(t)\). Indeed the fiber of
restriction is \(V_{t,j}=X_t(D_t-J_j)\), and the upper wire has no
\(H^1\). Apply III 23709--23772, the finite-coefficient signed Tate
rule, and the integral critical calculation of Lemma 2.1. Thus the arrow
is a real isomorphism and II 3313--3333 gives \[
                           d_\infty(r_{t,J_j})=\lambda_j(t).             \tag{3.3}
\]

For clarity its real inverse admits the following uniformly bounded
construction. Lift given leg data, after increasing by \(h\infty\), to
\(W_{X_t}(D_t+h\infty)\) using the general rational high quotient. Read
this lift on the added archimedean pin. There multiplication by \(J_j\)
is invertible by III 15028--15033, with duration divided by the
frequency at most \(h/2\), because the interval being inverted is
\(J_j\) and not the moving small letter. Apply that inverse and then
\(F_{t,j,\infty}^{-1}\). Multiply the resulting section by \(J_j\) and
subtract from the first lift. Its pin reading is zero and the leg data
are unchanged. Retract the ordinary increase from \(L_t\) using the old
wide splitting. Disjointness of the archimedean pin from the fixed leg
identifies the restriction at both ends. The subtraction is entirely in
the real realization. Its output lies in \(L_{t,\infty}\) by the exact
ordinary pin row, since \(D_t\) and \(D_t+h\infty\) are old wide. No
claim that this procedure returns integral lifts is needed. Every
operation is jointly real tame. This gives the desired inverse by
uniqueness.

\subsection{Two transports between the same old wide
wires}\label{two-transports-between-the-same-old-wide-wires}

Let \(v=2u\), \(\delta=v-u\). For either \(J\) use the cutoff step
\(s_J:Q_{u,J}(D_u)\to Q_{v,J}(D_u)\), and the increase
\(i_J:Q_{v,J}(D_v)\to Q_{v,J}(D_u)\) by \(\delta\infty\). The map
\(i_J\) is an integral isomorphism and has jointly real tame inverse.
The two legs \([u,v)\) and \(J\) are disjoint. III 15028--15048(3),
15266--15349, 15393--15457 gives joint real tameness of \(s_J\) and its
inverse in general rational families. It applies to arbitrary moderate
endpoint ratios, since the polynomial marker-ratio condition in part
(ii) applies to the pin-leg rule. The two operations can be calculated
at jointly high twists and transported back along the fixed leg by a
bounded archimedean increase.

At each individual index the arithmetic map \(s_J\) has only
finite-primary cokernel killed by the integer of III 15056--15079. With
coefficient dimension one its full length is \[
 d_\infty(s_{J_j})=\frac1b\sum_{p^m}\log p\ |[u,v)\cap p^{-m}J_j|
        =\frac1b\int_u^v
                    \bigl(\psi((j+1)/q)-\psi(j/q)\bigr)dq .           \tag{3.4}
\] Indeed the order of multiplication is allowed in either direction,
and one can first move to high integral twists. Changing back on \(J_j\)
uses an integral archimedean isomorphism. Endpoints have zero measure.
The first equality also uses II 3313--3333. There is no assumption about
a common denominator for the family.

Define real arrows between the same two real wires by \[
 T_J=r_{v,J,\infty}^{-1}i_{J,\infty}^{-1}s_{J,\infty}r_{u,J,\infty}.
\] They and their inverses are jointly tame by the preceding paragraphs.
These are only real arrows. For their local log determinants use the
volume origins of the actual integral wires. By composition and (3.3),
(3.4), \[
 d_\infty(T_{J_j})=\lambda_j(u)+d_\infty(s_{J_j})-\lambda_j(v).
\] The term \(d_\infty(i_J)\) is zero.

Put \(Z=W_{X_v}(D_u)\), let \(a:L_v\hookrightarrow Z\) be ordinary
increase, \(f:L_u\to Z\) cutoff increase, and \(R_J:Z\to Q_{v,J}(D_u)\)
the reading. Define \[
 B_J=r_{v,J,\infty}^{-1}i_{J,\infty}^{-1}R_{J,\infty}.
\] Naturality gives \(B_Ja_\infty=1\) and \(B_Jf_\infty=T_J\). Thus
\(B_{J_2}-B_{J_3}\) factors through \(Z_\infty/a_\infty L_{v,\infty}\).
The ordinary pin row makes this split quotient have dimension
\(\delta/b\). The closed-image rank formula {[}SAC II, Proposition
4.10{]} gives \[
                  r(T_{J_2}-T_{J_3})\le\delta/b.                 \tag{3.5}
\] Rank here means closed-image dimension. The real arrows are not
assumed rational.

\subsection{Small-rank determinant
comparison}\label{small-rank-determinant-comparison}

Use the closed-image argument of II 5143--5166. Set
\(S=T_{J_3}^{-1}T_{J_2}\) and \(Y=\overline{\operatorname{im}(S-1)}\).
By (3.5), \(Y\) has dimension at most \(\delta/b\). Both \(S\) and
\(S^{-1}\) preserve \(Y\), since they commute with \(S-1\). They induce
the identity on the quotient. Thus by Fubini the log determinant of
\(S\) equals that of its restriction to \(Y\).

Let \(C\) be the ambient unit ball and \(C'=C\cap Y\). Set
\(N=1+|\log u|\). Both \(S\) and \(S^{-1}\) are jointly real tame, so
some polynomial \(P\) and \(R_N=\exp(P(N))\) give \[
 h(S^{\pm1} C':R_N C')\le h(S^{\pm1}C:R_N C)\le e^{-2N}.
\] For an automorphism, changing source and target Haar origins together
leaves the determinant unchanged. We may therefore normalize
\(v_Y(C')=0\) separately at each index. No uniform control of that
normalization and no lattice on \(Y\) is required. If
\(\iota:Y\hookrightarrow L_{u,\infty}\) is the inclusion, then
\(\iota^{-1}(R_NC)=R_NC'\). Together with \(S^{\pm1}Y=Y\), the image
rule for cost and monotonicity give precisely the displayed
restricted-ball inequality.

With the Haar origin on \(Y\) normalized at \(C'\), the shrinking and
volume inequalities of II 1627--1637 give, for both signs, \[
 d_\infty(S^{\pm1})\le e^{-2N}+(\delta/b)\log R_N .
\] It follows that \(|d_\infty(S)|\ll u(1+|\log u|)^k\) for a fixed
\(k\). The local determinant identity and (3.4) now give (3.1). The
estimate is entirely real and uses both inverse bounds. There is no
inference from small rank to small arithmetic denominator.

\subsection{The reciprocal-integer grid and a Mellin
pole}\label{the-reciprocal-integer-grid-and-a-mellin-pole}

Put \(G(x)=\int_1^2 g(x/r)\,dr\). The integral in (3.1) equals
\(uG(1/u)\). For large even integers \(n\) this gives \[
          G(n)=-bn(\Delta_n-\Delta_{n/2})+O((1+\log n)^k).
\] Set \(L=\limsup_{n\to\infty}n^{1-\beta}|\Delta_n|\). Suppose
\(L<\infty\), since otherwise (3.2) follows immediately. Along the even
grid, \[
            \limsup n^{-\beta}|G(n)|\le b(1+2^{1-\beta})L .
\] The same upper bound holds over real \(x\to\infty\). Indeed \[
            G(x)=x\int_{x/2}^x g(y)y^{-2}\,dy ,
\] and the elementary bound \(\psi(y)\ll y\log(2y)\) gives
\(G(x)-G(n)=O(1+\log x)\) whenever \(n\le x<n+2\) and \(n\) is large.

The function \(G\) vanishes near zero. For \(\Re s>1\), absolute
convergence gives \[
 \int_0^\infty G(x)x^{-s-1}\,dx
 =\frac{2^{1-s}-1}{1-s}
       (2\cdot3^s-2^s-4^s)\frac{-\zeta'(s)}{s\zeta(s)}.               \tag{3.6}
\] Here the Euler-product logarithmic derivative counts prime powers
(\cite{dlmf}, Sections 25.2(iv) and 25.16(i)).
For \(0<\sigma=\Re s<1\) the first factor cannot vanish. Also \[
          2\cdot3^\sigma>2^\sigma+4^\sigma\ge |2^s+4^s|
\] by strict concavity. Thus the continuation of (3.6) has a nonzero
simple pole at \(\rho\). Its residue has absolute value \[
              B=\frac{m_\rho |(2^{1-\rho}-1)(2\cdot3^\rho-2^\rho-4^\rho)|}
                         {|\rho(1-\rho)|}.
\] Since \(L<\infty\), the integral in (3.6) is holomorphic for
\(\Re s>\beta\), so it agrees there with the displayed meromorphic
expression. Evaluate at \(s=\rho+\eta\) for \(\eta>0\) and multiply by
\(\eta\). The contribution up to any fixed cutoff tends to zero. Above a
sufficiently large cutoff one has \[
       |G(x)|\le \bigl(b(1+2^{1-\beta})L+\epsilon\bigr)x^\beta .
\] Using \(\eta\int_1^\infty x^{-1-\eta}\,dx=1\) and letting
\(\eta\downarrow0\), then \(\epsilon\downarrow0\), gives
\(B\le b(1+2^{1-\beta})L\). This proves (3.2). The classical existence
of a nontrivial zero, and the nonnegativity of both lengths, give the
claimed infinite family of exceptions.

To obtain (1.4), choose a nontrivial zero with \(\beta\ge1/2\),
available by existence and functional-equation symmetry. Nonnegativity
gives \[
 |\Delta_n|\le\max_{j=2,3}\lambda_j(1/n).
\] If \(\beta=1/2\), (3.2) gives the asserted strictly positive lower
bound directly. If \(\beta>1/2\), multiply along the subsequence in
(3.2) by \(n^{\beta-1/2}\); the limsup in (1.4) is then infinite. No
additional Riemann hypothesis is needed.

\section{The actual source-lattice projection
obstruction}\label{the-actual-source-lattice-projection-obstruction}

Let \(V\) be a critical scalar signed Tate word on the reference lattice
and let \(T\) be its finite uniquely divisible first cohomology, as in
Lemma 2.1. Choose \(I=[a,c)\) with \(0<a<c<2a\), and partition it into
finitely many nonempty subintervals \(I_1,\ldots,I_s\). Put \[
 U=V(I),\quad U_i=V(I_i),\quad
 L=\Gamma(U),\quad L_i=\Gamma(U_i),\quad
 Y=\Gamma_I(U),\quad Y_i=\Gamma_{I_i}(U).
\] The restrictions are actual integral leg quotients, computed at high
vertices if necessary. Integral subdivision in one doubling band gives
\(Y=\bigoplus_iY_i\), with integral projectors \(e_i\). The sections
\(L,L_i\) are evaluated lattices, even when their low twists are not old
wide.

\subsection{The boundary maps really are
onto}\label{the-boundary-maps-really-are-onto}

The two leg triangles start with \[
 V\xrightarrow{I_i}U_i\longrightarrow U_i|_{I_i}\longrightarrow V[1],
 \qquad
 V\xrightarrow{I}U\longrightarrow U|_I\longrightarrow V[1].
\] Multiplication by \(I-I_i\) on the middle terms, and the identity on
\(V\), define a morphism of triangles whose last arrow is also the
identity. Composition of leg multiplications is the original composition
in III 15091--15101.

On \(I_i\), the complementary multiplication is an integral isomorphism
by disjointness inside \([a,2a)\). On every other \(I_j\) its
restriction is zero, because that multiplication includes the
\(I_j\)-factor. The integral Chinese remainder calculation of III
13444--13458 therefore identifies the map on slots with the inclusion of
\(Y_i\) into \(Y\), using the preceding integral isomorphism
\(U_i|_{I_i}\simeq U|_{I_i}\). These statements can all be checked at
common high vertices and returned by integral archimedean disjointness.

Lemma 2.1 gives \(H^0(V)=0\), and Lemma 2.2 gives integral
\(H^1(U)=H^1(U_i)=0\), since their adjusted widths are \(|I|,|I_i|>0\).
Hence the long exact sequences give \[
 0\to L_i\xrightarrow{f_i}Y_i\xrightarrow{\partial_i}T\to0,
 \qquad
 0\to L\xrightarrow f\bigoplus_iY_i\xrightarrow{\partial}T\to0.
                                                                    \tag{4.1}
\] Naturality of the connecting morphism, with the identity on \(V[1]\),
gives \(\partial|_{Y_i}=\partial_i\) with the same sign for every \(i\).
In particular every \(\partial_i\) is epic. Their epimorphy has been
derived in the original category; it is not an additional assumption
about a general decomposition.

\textbf{Theorem 4.1 (partition and denominator quotients).} The actual
multiplication inclusions give \[
 L/\bigoplus_iL_i\simeq K:=\ker\bigl(T^s\xrightarrow{\Sigma}T\bigr),
 \qquad
 \ell\bigl(L/\bigoplus_iL_i\bigr)=(s-1)\ell(T).                     \tag{4.2}
\] For a nonconstant integer tuple \(\boldsymbol a=(a_i)\), put \[
 E=\sum_i a_i e_i,\qquad
 H=f_\infty^{-1}E_\infty f_\infty .
\] For every nonzero integer \(m\), the denominator sublattice on the
original source satisfies \[
                       L/L_{mH}\simeq T,\qquad D(mH)=\ell(T).       \tag{4.3}
\] Moreover \[
 H\in\operatorname{End}_{\mathsf Q}(\pi L)
       \quad\Longleftrightarrow\quad T=0
       \quad\Longleftrightarrow\quad
       H\text{ preserves the integral lattice }L.                 \tag{4.4}
\] The comparison \(f_\infty\) is a real isomorphism because its actual
cokernel is \(T\). The statement is pointwise and does not require a
uniform inverse estimate.

\textbf{Proof.} Let \(q=\bigoplus_i\partial_i:Y\to T^s\). It is epic,
and \(\partial=\Sigma q\). Thus \(fL=q^{-1}(K)\). Pulling back \(q\)
along \(K\hookrightarrow T^s\) gives an epimorphism \(q_L:L\to K\) with
kernel \(\bigoplus_iL_i\), proving the quotient formula. Additivity of
entropy and the split summation sequence on \(T^s\) give its length.

Consider the integral morphism \[
                         \theta_m=\partial\,mEf:L\to T.            \tag{4.5}
\] It factors through \(q_L\) and the map \(K\to T\),
\((t_i)\mapsto m\sum_i a_it_i\). Choose \(i,j\) with \(a_i\ne a_j\).
Inserting \(t,-t\) in these positions gives a composite
\(m(a_i-a_j)\operatorname{id}_T\), an isomorphism by unique
divisibility. Hence \(\theta_m\) is epic. This is an argument with
morphisms in \(\mathsf A\), and requires no choice of global lifts of
sections of \(q_L\).

It remains to identify its kernel with the correct denominator lattice.
On discrete sheaves the lattice inclusions and the equality
\(f_\infty mH=mE_\infty f_\infty\) give \[
 \begin{split}
 L_d\cap(mH)^{-1}(L_d)
 &=\{x\in L_d:mE_df_dx\in f_d(L_d)\}\\
 &=\ker(\partial_d\,mE_df_d).
 \end{split}                                                       \tag{4.6}
\] The first equality uses invertibility of \(f_\infty\); the second
uses the actual equality of image and kernel in (4.1). All images here
are sheaf images. By componentwise exactness {[}SAC II, Theorem 5.4{]},
the last term is the discrete component of \(\ker\theta_m\). Since
\(T_\infty=0\), the ambient Banach part of that kernel is all of
\(L_\infty\). It is therefore exactly the denominator sublattice
\(L_{mH}\) of {[}SAC II, Definition 8.1{]}, with its original integral
form. The epimorphism (4.5) proves the isomorphism in (4.3), and the
definition of denominator cost proves its length.

By {[}SAC II, Proposition 8.2{]}, the denominator quotient of a rational
lattice arrow is finite locally torsion. Equation (4.3), at \(m=1\),
makes this quotient uniquely divisible. These properties force \(T=0\).
Conversely, if \(T=0\), (4.1) makes \(f\) an integral isomorphism, whose
conjugate of \(E\) is integral. Integral preservation plainly implies
rationality. This proves (4.4). No claim that every rational arrow has
one global integer denominator is used. For a constant tuple, \(H=a\,1\)
and its denominator is zero, so the nonconstant hypothesis is necessary.
\(\square\)

For comparison, in an arbitrary integral splitting \(Y=\bigoplus Y_i\),
epimorphy of the total boundary alone does not imply (4.2). Put
\(T_i=\operatorname{im}(\partial|_{Y_i})\) and
\(L_i=\ker(\partial|_{Y_i})\). The general quotient is \[
          L/\bigoplus_iL_i
          \simeq\ker\bigl(\bigoplus_iT_i\xrightarrow{\Sigma}T\bigr).
                                                                    \tag{4.7}
\] It becomes \(K\) because every \(T_i=T\) was proved above. Likewise
the denominator quotient is generally the image of the weighted map from
this kernel, not necessarily all of \(T\). The actual positive subbands
supply exactly the missing epimorphisms.

Apply the theorem with \(I=[5,6)\) and its halves \([5,11/2)\),
\([11/2,6)\). The original integral projector exists throughout, and for
its real conjugate \(P\) on \(L\) every nonzero \(m\) gives
\(L/L_{mP}\simeq T_j(t)\). A nonzero \(T_j(t)\) therefore rules out
every finite integer denominator on the source lattice, and in fact
rules out rationality itself. Combined with Theorem 1.1 this gives
infinitely many such actual projections among the two specified
families.

\section{Scope}\label{scope-and-verification}

Theorem 1.1 answers the universal equality question of SAC III §42.3
negatively on the original reference lattice. Theorem 4.1 identifies the
canonical integral obstruction of a finite physical partition and the
exact denominator quotient on the source lattice. The proof establishes
infinitely many nonzero members of two explicit families. It does not
determine a particular numerical \(n\), select one of the two types for
a given \(n\), or classify every critical object.

All arguments are relative to the original SAC results and their
foundational inputs. In particular, SAC I, §5.1 adopts the Artin
holomorphy, critical-line and positive-interpolation inputs from the
companion paper \cite{artin}, including Theorem~1.1 (which covers the
trivial representation) and Corollary~6.5. We do not independently
prove these inputs. We introduce no additional Riemann hypothesis,
rational lattice-preservation axiom, or splitting assumption. The new
Mellin step uses classical zeta facts, including existence and
functional-equation symmetry of nontrivial zeros (\cite{dlmf}, Section
25.10(i)); it imposes no further Riemann hypothesis. The results of
this paper do not constitute a proof of the Riemann hypothesis.

\section*{Original sources and
attribution}\label{original-sources-and-attribution}

The source baseline is the commit given in Section~1. The principal
mathematical dependencies and their printed locations are:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Dependency
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Official printed location
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Integral categories, finite groups, reference lattice and local
realizations & II, pp.~17--18, 25, 32--35, 54 \\
Finite \v{C}ech recovery and universal splitting & I, pp.~56, 68--76; III,
pp.~145--146, 164--166 \\
Signed integral model and finite-coefficient equality & III, pp.~37--39,
75--76, 86--88, 182 \\
Actual legs and interval formulas (27.1)--(27.2) & III, pp.~184--190 \\
Short auxiliary intervals, original supports and seam allowances & III,
pp.~169--173, 189, 221--222 \\
Guard division in both translated orders & I, pp.~30, 75; III,
pp.~185--186, 230 \\
Haar origins, actual defects and real determinant estimate & II, pp.~16,
20--22, 36--39, 60--61 \\
Real cost completion and small-rank summation & II, pp.~388--390 \\
Rational denominators and original-support recovery & II, pp.~41,
185--186 \\
Strict inertia and the original critical question & III, pp.~287--290 \\
\end{longtable}

The arithmetic categories, reference lattice, entropy, realizations,
signed Tate operations, strict inertia, interval denominator formulas
and cost calculus are due to OpenAI {[}SAC I--III{]}. The zeta-zero
facts are classical and are recorded in {[}DLMF{]}. The contributions
proved here are the uniform real inverse at critical width, the actual
four-entropy comparison, the nonzero critical families and their
quantitative lower bound, and the exact source-lattice projection
criterion.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

When using a result from this paper, please cite the relevant theorem and the version of the paper used.

\appendix

\section{Uniform real inverses and the reference
criterion}\label{uniform-real-inverses-and-the-reference-criterion}

Source line references include blank lines and use the fixed commit
specified in Section 1. The auxiliary axes serve only in the proof. The
original differential has one live axis.

\subsection{Statement}\label{statement}

On a live axis \(x\) take a signed Tate word
\(V=\prod_{i=1}^m X_{q_i}(x)^{\sigma_i}\) with \(q_i>0\) and
\(\sigma_i\in\{1,-1\}\). Let \(D\) be a critical ordinary twist of
physical width \(d=-\sum_i\sigma_iq_i\). For a sufficiently large fixed
\(a>0\) use the actual pin differential \(f:L\to M\) with \[
 L=W_V(D+a\infty_x),\qquad
 M=\Gamma_{a\infty_x}(V(D+a\infty_x)).
\] Use the common integral live support of \(x\).

For fixed data put \(\nu=1\). We also use families with baseline
parameter \(\nu=1+|\log t|\), \(0<t\le1\), in the family conventions of
SAC III 2975--3003. Take a fixed finite list of sign patterns and a
bounded number of letters, with a common upper bound on the cutoffs,
\(q_i^{-1}\le\exp(O(\nu))\), and a common bounded ordinary twist
geometry on the fixed level. It suffices here to allow uniformly bounded
durations on a fixed finite set of pins. The support and test block are
fixed. All original letter costs are chosen from the same finite list.
This includes, for \(j=2,3\), \[
 V=X_t X_j X_{j+1}^{-1},\qquad D=(1-t)\infty_x .
\] For these families \(a\) is the fixed pin duration \(h\) used in the
main argument.

\textbf{Theorem A.1.} The real realization \(f_\infty\) is an
isomorphism. Its inverse is jointly tame in archimedean cost at the
baseline \(\nu\). For every member the inverse belongs to the cost
closure of the rational matrices on the original support. More
precisely, at each integer stage \(N\ge1\) there are supported rational
arrows \(g_N:M\to L\), jointly archimedean tame at parameter \(\nu+N\),
and uniform \(c,C>0\) such that \[
 r(1_M-fg_N)+r(1_L-g_N f)\le C e^{-cN}.
\] The assertion about rational arrows is pointwise in the family, with
uniform control of their real costs. It gives no polynomial bound in
\(\nu+N\) for the logarithm of a common denominator. In particular it
does not imply arithmetic vanishing or rationality of the real inverse.

The proof uses SAC III 13973--14068, 14979--15048, 15171--15203,
17986--18012, 23538--23667, together with SAC II 32964--33055. It
replaces one long archimedean pin computation by short successive
readings and sends the auxiliary width costs to distinct finite places.

\subsection{The auxiliary bands}\label{the-auxiliary-bands}

For an empty word the scalar critical differential already has its split
inverse. Suppose the word has \(m>0\) letters. Enlarge \(a\) initially
so that the fixed top vertex of every mixed comparison below, including
the cuts required to express a single division, has \(x\)-width
exceeding its old costs with allowance one. This is possible since the
number and types of letters, their upper cutoff bound and the ordinary
twist bounds control all \(x\)-masses and letter costs at that vertex.
At these top vertices SAC III 17986--18012 permits an \(x\)-allowance at
most one at the cost of an enlarged auxiliary width. Thus \(a\) can be
fixed before the cutoff \(t\) varies. If one started with a smaller old
wide \(a_0\), the same conclusion for its inverse follows by the split
comparison of the two pin presentations. Explicitly the larger source
has the smaller source as a split subobject, and the pin for the larger
source contains the old pin as its tail. The square of inclusions
commutes with the differential. Composing the larger real inverse with
the pin inclusion and a retraction onto the smaller source gives the
smaller real inverse.

Following SAC III 14010--14033 choose \(d_*>0\) so small that
\(2K d_*<b/2\) for a common upper bound \(K\ge 1\) on the relevant
positive Tate cost. On an auxiliary live \(z\) take \(Z_0\) of unary
width \(b/2\) as there. Repartition the original infinite test group to
have \(x,z\) as distinct live heads. For \(J=[u,v)\subset [d_*,2d_*)\)
write \[
 Y_J(Z)=\operatorname{coker}\big(W_{X_u(z)}(Z)\to W_{X_v(z)}(Z)\big).
\] At \(Z_0\) the low projective \(Y_J=Y_J(Z_0)\) is a summand of the
unit with rank \((v-u)/b\). These presentations are uniformly integrally
tame within this fixed auxiliary frequency range even for arbitrarily
short \(J\), by the common short Betti detector. In a mixed \(x,z\)
model a subscript \(J\) means taking this same step in the \(z\)-letter,
with the given background. Use the general rational family category of
SAC III 14979--14994 at parameter \(\nu+N\). In particular coefficients
in the next steps need only the archimedean cost bound, with arbitrary
individual integer denominators.

At low width keep this object in its step presentation. Only at the
common old wide \(Z_H\) do we identify it with the leg \(J\) in
background \(X_u\), by III 15004--15015 and 15091--15101. Include those
actual Tate presentations in the width budget. Thus the later thin and
thick rules have an actual leg input.

Let \(r_k=a2^{-k}\), \(s_k=r_k/2\), \(0\le k<N\). Subdivide the fixed
band into \(2^{N+c_0}\) equal intervals for a sufficiently large
constant integer \(c_0\). Take \(\kappa>0\) so small that
\(2\kappa(m+\sum_i C_i)<1/16\) for every pattern, with the actual letter
costs \(C_i\) of SAC III 2989--3003. At step \(k\) set \[
 \epsilon_k=\kappa r_k,\qquad I_k=\{i:q_i>2\epsilon_k\},\qquad
 q_{i,k}=\begin{cases}\epsilon_k&i\in I_k,\\ q_i&i\notin I_k,\end{cases}
 \qquad V_k=\prod_i X_{q_{i,k}}(x)^{\sigma_i}.
\] Only the letters in \(I_k\) are changed. No uniform positive lower
bound on \(q_i\) is needed. In particular a small unchanged cutoff \(t\)
still has \(1/t\le e^\nu\) at the family parameter \(\nu+N\). Each
changed interval has endpoint ratio greater than two. For each \((k,J)\)
take the lower comparison \(B=V_k(E)\to V\) on the \(J\)-quotient of SAC
III 23538--23619. For positive signs in \(I_k\) add an inner seam and
for negative signs in \(I_k\) subtract an outer seam. If there is no
change, \(E=0\) and the comparison is the identity. The possible changed
subsets are finite in number, so one may partition the family
accordingly as in SAC III 15095--15101.

Let \(w=t_z-t_x\). For \(i\in I_k\), on every color the unsmoothed inner
edge for \([A,C)=[\epsilon_k,q_i)\) has \(z\)-height \(u\) on
\([\log(A/u),\log(C/v)]\). The outer edge has \(z\)-height \(v\) on
\([\log(A/v),\log(C/u)]\). Their \(x\)-masses are \(uC/v-A\) and
\(vC/u-A\). Smooth inward for the first and outward for the second, over
widths \(2^{-N-c_0}\) in \(w\). The endpoint ratio on changed legs
leaves room for the inner smoothing, uniformly after increasing \(c_0\).
This keeps the thin and thick hypotheses of SAC III 15033--15048. The
total error in the signed \(x\)-mass from
\(\sum_{i\in I_k}\sigma_i(q_i-\epsilon_k)\) is bounded by
\(C'2^{-N-c_0}\), with a fixed \(C'\). Choose \(c_0\) large enough that
this is at most \(r_k/16\) for every \(k<N\). The \(z\)-masses are
\(O(1+N)\), and the supports have log span \(O(1+N)\) with moderate
derivatives. Since \(q_{i,k}\le2\epsilon_k\), the critical equality
gives \[
 \left|d+\sum_{i\in I_k}\sigma_i(q_i-\epsilon_k)\right|
           +\sum_i C_i q_{i,k}
 \le 2\kappa(m+\textstyle\sum_i C_i)r_k < r_k/16 .
\] At both \(x\)-twists \(D+r_k\infty_x\) and \(D+(r_k-s_k)\infty_x\)
the width minus the old letter cost for \(B\) is at least \[
 r_k/2-2\kappa(m+\textstyle\sum_i C_i)r_k-r_k/16\ \ge\ 3r_k/8 .
\] Choose the \(x\)-allowance for \(E\) at most \(r_k/8\) by SAC III
17986--18012. The required \(z\)-allowance is moderate. At the top
\(D+a\infty_x\) also choose the \(x\)-allowances at most one on all
comparison vertices.

For each member and stage, one \(H_N\), moderate at \(\nu+N\), suffices
for every required \(z\)-width at these vertices, jointly over \(J,k\).
Increase \(Z_0\) by a sum of pins of total mass \(H_N\) at distinct
moderate primes, each of duration at most \(d_*\). There are moderately
many such primes, for example by the upper bound on the \(n\)-th prime
used in SAC III 13818--13825. Denote the result by \(Z_H\). The
comparison \[
 \iota_J:Y_J\to Y_J(Z_H)
\] is an isomorphism in the general rational family category. Indeed the
maximum duration of any one of these pins divided by any frequency in
\(J\) is at most one, exactly the hypothesis of SAC III 15028--15033 and
its mixed-pin proof in 15100--15125. Equivalently subdivide by rational
places using binary excision and take the step inverse on each
finite-place band. Only the maximum individual duration enters this
ratio. The return \(\iota_J^{-1}\) is archimedean tame. This is one
place where no assertion about the logarithm of its common denominator
is made.

\subsection{Two comparison maps and a
section}\label{two-comparison-maps-and-a-section}

At the fixed top there is a jointly archimedean tame rational map \[
 \alpha_{\rm top}:Y_{B,J}(D+a\infty_x,Z_H)\to L\boxtimes Y_J(Z_H)
\] by the thin and thick divisions of SAC III 15033--15048 and
23567--23619. These are single divisions through regular multiplications
judged on the quotient by \(J\) in the general rational family category.
Intermediate vertices including auxiliary cut vertices are old wide by
choice of \(a,H_N\). The original \(V\) side has no seam. Superscripts
on sections are suppressed when only degree zero remains.

Let \(Q_k=\Gamma_{s_k\infty_x}(V(D+r_k\infty_x))\) be the ordinary
\(k\)-th slice. The same comparison on its pin is an isomorphism \[
 \alpha_{\rm slice}:Q_{B,J,k}\longrightarrow Q_k\boxtimes Y_J(Z_H)
\] in this family category. Indeed each replacing \(x\)-leg has
frequencies at least \(\epsilon_k\) and \(s_k/\epsilon_k=1/(2\kappa)\),
so multiplication by the leg is invertible on the marker. The unchanged
letters are background throughout these inversions. For each seam, write
\(\tau=t_x-t_z\), \(b_\tau=e^{-\tau}\). The \(z\)-thickness is bounded,
the \(x\)-thickness is \(\le C b_\tau\), and
\(b_\tau\in[c\epsilon_k,C]\) on a log interval of length \(O(1+N)\). In
the archimedean guard of SAC I 2491--2506 choose a separating point of
the active sign at distance \(c\epsilon_k/2\) from zero. The pin term is
\(O(s_k/\epsilon_k)=O(1)\), and the denominators in the two integrals
have absolute values at least \(b_\tau/2\). Thus the guard at \(z\) is
archimedean of duration \(O(1+N)\). It acts invertibly on \(J\) by the
polynomially bounded marker ratio. Here is the required two-order guard
argument. Before imposing \(J\), take the quotient by one seam edge
\(E\), and write \(R(T)\) for its sections at sufficiently high twists.
The pair \((E,P)\), with \(P=s_k\infty_x\), is regular. Guard incidence
factors multiplication by the \(z\)-guard \(G\) through multiplication
by \(P\): \[
 \begin{gathered}
 h_T:R(T)\longrightarrow R(T-P+G),\\
 m_{P,T-P+G}h_T=m_{G,T},\qquad
 h_{T+P}m_{P,T}=m_{G,T}.
 \end{gathered}                                                  \tag{A.1}
\] The second subscript of a multiplication denotes its source twist.
Both identities start at \(R(T)\). To prove the second, postcompose with
\(m_{P,T+G}\), use the first identity at \(T+P\), commute the
multiplication square, and cancel this monomorphism. These are the
translated identities of SAC I, Lemma 11.21, pp.~75--76 (6355--6384).
Unique projective recovery is justified by I 6237--6246 and III
11806--11819. The factor commutes with the incoming \(z\)-step by the
same uniqueness. Thus both identities pass to its cokernel. On
\((E,J)\), multiplication by \(G\) is an isomorphism at both translated
twists: use the pin-step rule and then take the edge cone. The two
identities and the commuting \(G,P\) square give both inverses of
\(m_P\) on \((E,J)\). Koszul symmetry therefore makes \(m_E\) invertible
on \((P,J)\). Each comparison division is consequently invertible on the
short marker.

This argument uses regularity of the pair \((E,P)\); it does not assert
regularity of the three-cut list \((E,P,J)\). The extra finite \(x\)-pin
used to make the calculation high is disjoint from \(P\) and preserves
its slot. The common \(z\)-width budget includes all guard translations.

There is a jointly archimedean tame rational section \(s_{B,J,k}\) of \[
 Y_{B,J}(D+r_k\infty_x,Z_H)\to Q_{B,J,k}.
\] The ordinary \(s_k\)-restriction before imposing \(J\) is a split
epimorphism at the upper \(z\)-endpoint by old wideness of both
\(x\)-vertices. The quotient of the target by \(J\) is split in the
general rational family category. The two marks lie on distinct axes,
with no edge \emph{cuts} among these two marks. The seam \(E\) is part
of the twist. One may thus first lift the target quotient by a section,
then use the ordinary restriction section, then project to the source
quotient. This step uses only SAC III 15017--15027. Its integral
counterpart is not inferred.

\subsection{The triangular lift and elimination of the auxiliary
axis}\label{the-triangular-lift-and-elimination-of-the-auxiliary-axis}

Define \[
 t_{J,k}=(1\boxtimes\iota_J^{-1})\alpha_{\rm top}\,\mathrm{inc}_B\,
 s_{B,J,k}\alpha_{\rm slice}^{-1}(1\boxtimes\iota_J)
 \colon Q_k\boxtimes Y_J\to L\boxtimes Y_J ,
\] where the middle increase adds \((a-r_k)\infty_x\).

The compatibility of the high and short comparisons is verified by a
finite diagram. This also proves both triangular identities
independently of any limit.

Choose a fixed sufficiently large finite \(x\)-pin \(U\), disjoint from
infinity. At \(D+y\infty_x+U,Z_H\), for \(y\in\{0,r_k-s_k,r_k,a\}\), all
vertices of every single-division comparison are old wide. The original
word costs and all intermediate \(x\)-masses are bounded. Taking
\(x\)-allowances at most one at these raised vertices, as above, allows
\(U\) to be fixed independently of \(t,J,k,N\). Only the auxiliary
\(z\)-budget increases.

Write \(A^+(y)\) for the high \(J\)-quotient of the original word and
\(B^+(y)\) for that of the lowered word. A superscript-free symbol is
used only where the unraised vertex is old wide. Let \(j\) denote
increase by \(U\), and \(i\) increase in \(y\).

First verify naturality of each division. For a positive letter with
inner seam \(E\) and interval \(I\), the factor \[
 d_T:F(T+E)\longrightarrow F(T+I)
       \quad\hbox{satisfies}\quad m_Ed_T=m_I .
\] For a negative letter with outer seam it is \[
 d_T:F(T-E)\longrightarrow F(T-I)
       \quad\hbox{satisfies}\quad m_Id_T=m_E .
\] The equations are in the corresponding common translated target. The
thin or thick rule supplies factorization, and the dividing
multiplication on the \(J\)-quotient is split monic by III, Theorem
27.3(1). A retraction computes the unique factor. Multiplying a proposed
naturality square by that monomorphism, commuting the original
increases, and cancelling proves the square. Thus the factors are
independent of retractions and natural at all the listed vertices.
Applying them successively gives \(\alpha_y^+:B^+(y)\to A^+(y)\), with
\[
                    j_A\alpha_{\rm top}=\alpha_a^+j_B.          \tag{A.2}
\] No regularity of a list containing all the seam cuts is used.

The original high objects form the split flag \[
 A^+(0)\subseteq A^+(r_k-s_k)\subseteq A^+(r_k)\subseteq A^+(a).
                                                                    \tag{A.3}
\] Here the \(x\)-pin and the \(z\)-step are marks on separate isolated
vertices. Disjointness of \(U\) from infinity, preserved on taking the
\(J\)-cone, gives the canonical identifications \[
 \begin{split}
 M\boxtimes Y_J(Z_H)&\simeq A^+(a)/A^+(0),\\
 Q_k\boxtimes Y_J(Z_H)&\simeq A^+(r_k)/A^+(r_k-s_k).
 \end{split}                                                       \tag{A.4}
\] The analogous quotient of \(B^+\) is \(Q_{B,J,k}\). These are the
disjoint pin and recovery rules of I, pp.~68--74, and III, pp.~145--146,
165--166. The quotient of \(\alpha^+\) in the second line of (A.4) is
the short comparison \(\alpha_{\rm slice}\); this fixes its
compatibility with \(\alpha_{\rm top}\) at a common high presentation.

Let \(q_B:B(r_k)\twoheadrightarrow Q_{B,J,k}\) and choose the section
\(s_B\) constructed above. Conjugate \((f\boxtimes1)t_{J,k}\) by
\(\iota_J\). Naturality and (A.2) represent its full-pin reading in
\(A^+(a)/A^+(0)\) by \[
       i^A_{r_k,a}\alpha_{r_k}^+j_Bs_B\alpha_{\rm slice}^{-1}.
                                                                    \tag{A.5}
\] Its projection to \(A^+(a)/A^+(r_k)\) is exactly zero, since it
factors through \(A^+(r_k)\). Its projection to the next subquotient,
defined on that kernel, is exactly \[
             \alpha_{\rm slice}\,q_Bs_B\,\alpha_{\rm slice}^{-1}=1.
                                                                    \tag{A.6}
\] This proves, respectively, the zero reading on the already treated
prefix \([0,a-r_k)\) and the identity on the current slice of length
\(s_k\). The first prefix is empty. Returning along \(\iota_J^{-1}\)
preserves both identities. They hold as identities of actual matrices in
the general rational family category, before taking a real realization.
In particular no inverse estimate at ratio \(a/\epsilon_k\) or \(a/t\)
is being assumed.

Choose a split subdivision of \(M\) into the \(Q_k\) and the final slice
of length \(r_N\) by SAC III 11824--11840. It is jointly tame at
parameter \(\nu+N\) since it takes \(N\) controlled levels. Use one
splitting compatible with the flag (A.3), and denote its projections to
\(Q_k\) by \(\pi_k\). On a residual with preceding coordinates zero,
this is the canonical next-subquotient map. Starting with \(g_{J,0}=0\)
put \[
 g_{J,k+1}=g_{J,k}+t_{J,k}(\pi_k\boxtimes1)
 [1-(f\boxtimes1)g_{J,k}].
\] The two identities just verified show inductively that the residual
has zero readings on the first \(k+1\) slices. All matrices are jointly
archimedean tame by the polynomial-depth circuit estimate, SAC II
32982--33017. The residual after \(N\) steps has rank at most
\(r_N(v-u)/b^2\) by subtraction on the low split flags (III
13973--13981). Equivalently, transport by \(\iota_J\) to \(Z_H\) and
apply the high leg box formula of III 15171--15194. The factor from
\(Z_H\) does not enter this rank estimate, since \(\iota_J^{-1}\) has
already been applied to the actual quotient.

Reassemble the full low band by \(N+c_0\) binary levels of the split
flags of SAC III 14010--14037. The rank of the full error is at most
\(r_Nd_*/b^2\). Use \(N\) fresh auxiliary axes in disjoint infinite
subgroups of the original test group, all disjoint from the retained
group headed by \(x\). Use the chosen test-block presentation of \(f\),
which does not involve the extra test axes. Enlarging the support of
this presentation preserves it by SAC III 15375--15382. Each pair trial
may use the two disjoint live groups headed by \(x\) and its own
\(z_i\). Write \(e_i\) for the whole-band projection on axis \(i\). The
corresponding trial \(T_i:M\to L\) after inclusion and projection
satisfies \[
 r(e_i-fT_i)\le r_Nd_*/b^2
\] where on \(M\) the symbol \(e_i\) includes the identity on the
\(x\)-factor. Define \[
 g_N=\sum_{i=1}^N\Big(\prod_{j<i}(1-e_j)\Big)T_i .
\] All earlier projections commute with \(f\) and the relevant trial by
support disjointness. The all-complement projection has rank
\((a/b)(1-d_*/b)^N\) by the external length calculation in SAC III
13973--13982 and 14037--14057. Therefore \[
 r(1-fg_N)\le (a/b)(1-d_*/b)^N+N r_Nd_*/b^2 .
\] More explicitly, with \(P_{<i}=\prod_{j<i}(1-e_j)\), the actual error
identity is \[
 1-fg_N=\prod_{i\le N}(1-e_i)+
              \sum_{i\le N}P_{<i}(e_i-fT_i).
\] For each finite set of axes, the external rank formula and
inclusion--exclusion compute the all-complement term. No uniform
unbounded-arity tensor theorem is needed. Binary reassembly likewise
uses fixed binary splittings at depth \(N+c_0\); it does not apply a
bounded-piece family theorem once to an exponentially large subdivision.

Only pair constructions and \(N\) products of the bounded projections
were used, so \(g_N\) is rational at each index and jointly archimedean
tame at \(\nu+N\). For each member the estimates concern its given
finite presentations of \(L,M\) on the original live support. The
presentation formats are independent of the approximation stage \(N\)
and moderate at the baseline \(\nu\).

\subsection{Real summation}\label{real-summation}

On the reference lattice \(W\), SAC III 23709--23772 and SAC II Theorem
7.8 give an isomorphism \(f_\infty\). Ranks of rational matrices equal
ranks after real realization. Hence \[
 r(1-g_Nf)=r(1-fg_N),\qquad
 r(g_{N+1}-g_N)\le r(1-fg_{N+1})+r(1-fg_N).
\] For the first equality use conjugation by \(f_\infty\), and for the
second use multiplication on the left by \(f_\infty\). Both rank bounds
therefore decay exponentially in \(N\) with uniform constants. The real
consecutive differences have weight at most zero at parameter \(\nu+N\).
Apply SAC II Lemma 55.3(3), with baseline \(\nu\) and extra parameter
\(N\), to obtain weight at most \(-N^2\) at the baseline \(\nu\). Lemma
55.3(2) sums the series of differences in cost to a jointly tame real
limit after adding the initial term. The same estimates send both
residuals to zero in cost for each fixed member. Composition is
continuous in cost by SAC II 32918--32945, hence the limit is the real
inverse. At each index it lies in the cost closure of the original
rational supported matrices. This proves Theorem A.1. \(\square\)

\subsection{The reference criterion}\label{the-reference-criterion}

Write \(A'_S\) for the supported integral ring of SAC III 2913--2944.
Use the integral images of the given idempotents in finite powers of the
reference lattice and put \(C=\operatorname{coker}_{\mathsf A} f(W)\).

\textbf{Theorem A.2.} The following conditions are equivalent for the
fixed word and twist.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(H^1_{\rm arith}(V(D);\pi\mathsf W)=0\) in \(\mathsf Q\).
\item
  \(C=0\) integrally.
\item
  \(f\) has a two-sided inverse over \(A'_S\).
\item
  \(H^1_{\rm arith}(V(D);U)=0\) for every permitted rational
  live-support input \(U\).
\item
  The reference entropy defect \(\ell(C)=d_\infty(f(W))\) vanishes.
\end{enumerate}

\textbf{Proof.} Lemma 2.1 proves on the actual integral complex that the
differential is monic, that its finite cokernel is uniquely divisible
and represents the original critical cohomology, and that
\(d_\infty=\ell(C)\) with faithful entropy. Thus 1, 2 and 5 are
equivalent.

If 2 holds, the integral inverse \(s:M(\mathsf W)\to L(\mathsf W)\)
exists. For this fixed word take \(\nu=1\) in Theorem A.1. Uniqueness
gives \(s_\infty=f_\infty^{-1}\) on the two idempotent images, so \(s\)
satisfies the singleton real bound of {[}SAC II, Definition 8.3{]}.
Integrality gives denominator one. The projection onto \(M(\mathsf W)\)
and the inclusion of \(L(\mathsf W)\) are tame integral arrows {[}SAC
II, Proposition 8.5 and Corollary 8.13{]}. Hence each entry of the
ambient extension already belongs to \(A\subseteq\Lambda\) by {[}SAC II,
Lemma 8.4 and Definition 8.11{]}. For each entry its graph modulo every
prime power is the positive primitive relation using only the original
supported matrices obtained as follows. Project the inserted input onto
the target idempotent, quantify a vector fixed by the source idempotent
mapping to that projection under \(f\), and take its designated output
coordinate. Existence and uniqueness follow from the reduced
isomorphism. For one fixed prime the normalized graph gap is zero along
\(m=p^k\to\infty\). SAC II Theorem 25.11(iv), 15959--15995, now gives
the original integral support for each entry. Thus 3 holds. Evaluation
proves \(3\Rightarrow4\), and \(4\Rightarrow1\) is immediate.
\(\square\)

The equivalence uses the real estimate of Theorem A.1 for this
differential. The criterion is pointwise in the word and twist. Real
convergence by itself supplies neither a rational inverse nor a
vanishing defect.

\end{document}